\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.92]{helvet}

\usepackage{microtype}
\usepackage{geometry}
\usepackage{array,booktabs,enumitem,needspace,titlesec,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{HTML}{122F42}
\definecolor{sea}{HTML}{00685F}
\definecolor{muted}{HTML}{475D6C}
\definecolor{hair}{HTML}{A4B7BA}
\definecolor{rust}{HTML}{994514}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdftitle={Fast Witness Recovery for Weighted Linear Delta-Matroid Intersection},
  pdfsubject={Randomized algorithms for combinatorial optimization},
  pdfauthor={Kazuki Matoya},
  pdfkeywords={linear delta-matroid, intersection, polynomial matrix, Lean 4}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid \pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15\fi
\input{glyphtounicode}
\newtheoremstyle{statement}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
  {\itshape}{}{\bfseries\color{ink}}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\upshape(#3)}}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\setlist{leftmargin=1.75em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\mathbb K}
\newcommand{\Lrat}{\mathbb K(z)}
\newcommand{\Rpol}{\mathbb K[z]}
\newcommand{\Z}{\mathbb Z}

\newcommand{\softO}{\widetilde O}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\dt}{\mathbin{\triangle}}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\costB}{\mathcal B}

\newcommand{\fr}{\mathsf{free}}
\newcommand{\ke}{\mathsf{in}}
\newcommand{\dr}{\mathsf{out}}
\newcommand{\fail}{\mathsf{none}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\mass}[1]{\lvert #1\rvert_1}
\newcommand{\ord}{\nu}
\newcommand{\alg}[1]{\text{\normalfont\scshape #1}}

\newif\ifrepositoryonline
\repositoryonlinetrue
\newcommand{\companion}{%
  \ifrepositoryonline
    \href{https://github.com/tomabou/deltamatroid-intersection}{\nolinkurl{tomabou/deltamatroid-intersection}}%
  \else
    \nolinkurl{tomabou/deltamatroid-intersection}%
  \fi}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hxp}[1]{\href{https://hexagonmath.org/#1}{\nolinkurl{hexagon:#1}}}
\newcommand{\axp}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\pick}{pick}

\DeclareMathOperator{\Bound}{Bound}
\newcounter{procedure}
\newenvironment{procedure}[2]{\par\medskip\noindent\begin{minipage}{\linewidth}
   \refstepcounter{procedure}\label{#1}
   {\color{sea}\hrule height .8pt}\vspace{5pt}
   \noindent{\bfseries\color{sea}Algorithm \theprocedure}\quad\textbf{#2}\par
   \vspace{4pt}{\color{hair}\hrule}\vspace{2pt}
   \small\begin{enumerate}[leftmargin=2.1em,label=\textcolor{muted}{\arabic*},labelsep=.8em,
                          itemsep=1.6pt,topsep=4pt]}
   {\end{enumerate}\vspace{1pt}{\color{hair}\hrule}\end{minipage}\par\medskip}

\newcommand{\MSTitle}{Fast Witness Recovery for Weighted Linear Delta-Matroid Intersection}
\newcommand{\MSPaperTitle}{Fast Witness Recovery for Weighted Linear Delta-Matroid Intersection}
\newcommand{\MSDisplayTitle}{Fast Witness Recovery for Weighted\\Linear Delta-Matroid Intersection}
\newcommand{\MSShortTitle}{Witness Recovery for Linear Delta-Matroid Intersection}
\newcommand{\MSRecord}{Hexagon 2612.09200}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.09200}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.09200v1}{v1}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{31 December 2026}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:proof}
\newcommand{\MSProofURL}{https://github.com/tomabou/deltamatroid-intersection/tree/9b5e57bc60f285f3674bad76a0fd12a35676eee5}
\newcommand{\MSProofID}{9b5e57bc60f2}
\newcommand{\MSDeclaration}{Delta.weighted\_delta\_intersection}
\newcommand{\MSProofFile}{https://github.com/tomabou/deltamatroid-intersection/blob/9b5e57bc60f285f3674bad76a0fd12a35676eee5/Delta/Main.lean\#L50}
\newcommand{\MSTextWidth}{152mm}

\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\begin{document}
\maketitle
\begin{abstract}
Every vertex of a triangle with profits $3,2,2$ belongs to some optimal pair. Yet choosing the two vertices worth $2$ gives $4$ instead of $5$. For two linear delta-matroids on $N>0$ elements over any common field, we recover a maximum-weight common feasible set with high probability whenever one exists. We allow signed integer weights. One random labeling guides an entire trial, avoiding up to $N$ separate optimizations. If square products of order $b$ cost $O(b^\omega)$ with $\omega\ge2$, every tape uses $\widetilde O(N^{\omega-1}(N+\sum_e |w_e|))$ unit-cost operations in a nonuniform arithmetic and comparison model. Unit weights give $\widetilde O(N^\omega)$. Every returned set is feasible. An unlucky trial can return a suboptimal set or report failure on a feasible input. For projections we count both private dimensions and one extra index and recover both witnesses. Lean 4 verifies feasibility, success probability and worst-case cost.
\end{abstract}
\MSGuide{Follow the triangle in Section~\ref{sec:idea}, then see Section~\ref{sec:projected} for projection and Section~\ref{sec:proof} for the Lean proof.}

\section{Introduction}\label{sec:intro}
On four vertices let the red graph have edges $12,34$ and the blue
graph edges $13,24$. They share no edge, yet both can pair all four
vertices. Suppose now that each vertex
has a profit. Which set of vertices of largest total profit can be paired
in \emph{both} graphs, allowing the partners to change with the color?

This question already appears in the principal minors of two matrices.
For a forest, orient every edge and put $1$ and $-1$ in the two
corresponding positions of its adjacency matrix, with zeros elsewhere.
The principal minor on $Z$ is nonzero exactly when the forest induced by
$Z$ has a perfect matching. Indeed, a contributing permutation has only
transpositions, and two distinct perfect matchings would give a cycle.
For general graphs the analogous statement uses independent
indeterminates in the Tutte matrix~\cite{KW}. Thus the object that must
survive both tests is a \emph{set of indices}. It can be considerably
less obvious how to choose that set than how to test it.

Even knowing the optimum and which elements occur in \emph{some}
optimum leaves a compatibility problem. Take the same triangle on both
sides, with profits $3,2,2$ (Figure~\ref{fig:choices}). The optimum is five. Every vertex occurs in
an optimum, but the two vertices of profit two cannot be used together
at that value. A search must remember earlier choices. Recomputing the
optimum after each choice solves this problem at the price of up to one
full optimization per vertex. We show how to retain precisely the
comparisons that are needed as the choices accumulate.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
   dot/.style={circle,minimum size=.44cm,inner sep=0pt,font=\small\bfseries},
   selected/.style={dot,draw=sea,text=white,fill=sea},
   other/.style={dot,draw=hair,text=muted,fill=white}]
\foreach \offset/\i/\j/\k in {-4.65/1/2/3,0/1/3/2,4.65/2/3/1}{
 \begin{scope}[shift={(\offset,0)}]
   \coordinate (1) at (0,1.10);
   \coordinate (2) at (-1.04,0);
   \coordinate (3) at (1.04,0);
   \draw[hair,thin,densely dashed] (1)--(2)--(3)--cycle;
   \draw[sea,line width=1.35pt] (\i)--(\j);
   \node[selected] at (\i) {\i};
   \node[selected] at (\j) {\j};
   \node[other] at (\k) {\k};
   \ifnum\i=1
      \node[font=\small,text=ink] at (0,-.59) {$3+2=\mathbf{5}$};
   \else
      \node[font=\small,text=ink] at (0,-.59) {$2+2=4$};
   \fi
 \end{scope}
}
\end{tikzpicture}
\caption{The three nonempty feasible sets. Solid edges indicate the
chosen pairs. Vertices $2$ and $3$ each occur in an optimum, but
choosing them together costs one unit of profit.}
\label{fig:choices}
\end{figure}

\subsection{The problem and the result}\label{sec:result}
A delta-matroid is a nonempty family of subsets of a finite set $E$
satisfying symmetric exchange. For feasible $X,Y$ and $e\in X\dt Y$
there is $f\in X\dt Y$, possibly $e$ itself, for which
$X\dt\{e,f\}$ is feasible~\cite{Bouchet}. Here $\dt$ denotes symmetric
difference. In a linear presentation, a matrix $A$ with $A\tr=-A$ and
a \emph{twist} $\widehat S\subseteq E$ represent the family
\[
 \mathcal F(A,\widehat S)=
 \{Z\subseteq E:\det A[Z\dt\widehat S]\ne0\},
 \qquad \det A[\varnothing]=1.
\]
Brackets denote principal submatrices. We allow an arbitrary diagonal
in characteristic two. We call a skew-symmetric matrix with zero
diagonal \emph{alternating} in all characteristics. The proofs use
only the displayed test and the transpose identity.

The input consists of two such presentations $(A_i,\widehat S_i)$ over
a common field $\F$, and weights $w:E\to\Z$. Write $N=|E|$ and
$\Lambda=N+\sum_{e\in E}|w_e|$. We seek $Z$ in the intersection
maximizing $w(Z)=\sum_{e\in Z}w_e$. If the intersection is empty the
correct answer is $\fail$.

\begin{theorem}[Weighted witness recovery]\label{thm:main}
Fix $c>0$. Suppose square products of order $b\ge1$ over $\F$ cost
at most $Cb^\omega$ primitive operations, including output, for
$\omega\ge2$ and $C\ge0$. For each $E$ and $\F$ there is a single
finite randomized arithmetic and comparison program for all the above
inputs. For $N>0$ it has the following guarantees.
\begin{enumerate}
\item Every set returned is common feasible. On an infeasible input the
answer is always $\fail$.
\item With probability at least $1-(N+1)^{-c}$ the answer is correct,
including optimality on feasible inputs.
\item On every random tape, the cost is at most
\begin{equation}\label{eq:bound}
 \costB(N,\Lambda)=
 12\cdot10^{14}\ceil c\,(C\,40^{\omega-2}+2)\,
 N^{\omega-1}\Lambda\,
 \bigl(\ceil{\log_2(\Lambda+1)}+7\bigr)^{32}.
\end{equation}
\end{enumerate}
At $N=0$ the program returns the empty set at cost one.
\end{theorem}

The soft bound is $\softO(N^{\omega-1}\Lambda)$ for fixed $c,C,\omega$.
For $|w_e|\le W$ this gives $\softO((1+W)N^\omega)$ and for unit
weights it gives $\softO(N^\omega)$. The distinction between total and
maximum weight matters. One weight of magnitude $N$ and $N-1$ unit
weights still give $\Lambda<3N$. The square-product hypothesis is
concrete. The accompanying proofs instantiate it with $(\omega,C)=(3,17)$
and $(\log_2 7,387)$ using ordinary and Strassen
multiplication~\cite{Strassen}. No attainment of an infimum of
exponents is presumed.

\lead{The scope of the claim}
We count scalar field operations and zero tests, weight arithmetic and
comparisons, and individual accesses. Random bits and output are
charged. A program is a \emph{nonuniform} decision tree. Its path
length is bounded, and its construction time and description size are
outside the model. The program precedes the matrices, twists, all
integer weights and the tape. Section~\ref{sec:assembly} explains why
a finite tree suffices even for unbounded weights. This is a
pseudopolynomial arithmetic bound. It gives neither a uniform RAM
implementation nor a bit-complexity bound. On a feasible instance an
unlucky tape may produce $\fail$ or a suboptimal feasible set. A lone
$\fail$ therefore does not certify infeasibility.

\lead{Private indices}
In a projected presentation the two matrices may also have their own
private indices $X_1,X_2$. A public set $Z$ must have an extension
$Z\sqcup U_i$ in each family, with $U_i\subseteq X_i$.
Corollary~\ref{cor:projected} returns all three sets in one call with
$m=N+|X_1|+|X_2|+1$ in place of $N$, at an additional cost of at most
$6m$. We include the private dimensions even if the public set is small.

\subsection{Why recovering a witness has been difficult}\label{sec:history}
Bouchet's theory~\cite{Bouchet,BMatch} places bases, matchable vertex
sets and their twists in a common framework. The change from one
family to two is substantial. In a single alternating presentation one
can optimize by finding a maximum-weight column basis in a
contraction representation~\cite[Theorem~2]{KW}. Two families can
already impose a parity constraint on a linear matroid.

To see this, take a full-row-rank representation $[I\ D]$ with basis
columns $R$. Use
\[
 A_1=\begin{pmatrix}0&D\\-D\tr&0\end{pmatrix},\qquad
 \widehat S_1=R,\qquad
 A_2=\bigoplus_{\{i,j\}\in\Pi}\begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \qquad\widehat S_2=\varnothing ,
\]
where $\Pi$ partitions the columns into pairs. The first test says
that the columns entering $R$ replace equally many leaving columns
through a nonsingular submatrix of $D$. The second says that no pair
is broken. The common sets are exactly the parity bases. Putting each
pair's profit on just one endpoint preserves its value. This also
illustrates the role of actual output. A parity basis identifies a
collection of pairs that can be used together. Allowing private rows
also lets us find an independent union of pairs of unrestricted size and a
minor certifying its independence (Section~\ref{sec:pairs}).

Geelen, Iwata and Murota~\cite{GIM} developed an augmenting algorithm
for linear delta-matroid parity. A direct sum of two presentations
with corresponding elements paired expresses common feasibility as
parity. Kakimura and Takamatsu~\cite{KT} asked how large a matching can be
when its covered vertices must be feasible in a projected linear
delta-matroid. They gave algorithms for special cases. In the language
of intersection, a matching of size $k$ respecting the constraint gives
a common set of size $2k$ with the graph's matching delta-matroid,
and conversely. Koana and
Wahlstr\"om~\cite{KW,KWfull} separated three tasks that can easily be
confused here. They found arbitrary witnesses by fast algebraic
updates, encoded the optimum in a polynomial, and obtained optimal
witnesses by self-reduction. They asked whether the last step could avoid a factor
of $N$~\cite[p.~62:8]{KW}. Table~\ref{tab:history} locates the
improvement in the search bound.

\begin{table}[htbp]
\centering\small
\caption{Comparison on unprojected alternating matrices of order $N$
with weights in $\{1,\ldots,W\}$. The first three rows count field
operations in the STACS paper~\cite{KW}. The last counts primitive
operations along a path of the nonuniform program in
Theorem~\ref{thm:main}. The requested output is correct with high
probability in all four rows.}
\label{tab:history}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Output & Operations & Field size & Reference\\
\midrule
Any common set & $O(N^\omega)$ & $\Omega(N^3)$ & \cite[Cor.~4]{KW}\\
Optimum value & $O(WN^\omega)$ & $\Omega(N^2)$ & \cite[Thm.~5]{KW}\\
Optimal set & $O(WN^{\omega+1})$ & $\Omega(N^2)$ & \cite[Cor.~6]{KW}\\
\addlinespace[2pt]
\textbf{Optimal set} & $\softO(WN^\omega)$ & any & Theorem~\ref{thm:main}\\
\bottomrule
\end{tabular*}
\end{table}

There are two distinct obstacles to transferring fast feasibility
search to this setting. First, during feasibility search one can
preserve a nonzero determinant. For optimization a nonzero determinant
may already have lost its extremal coefficient. Second, a subproblem
on half the elements may still see nearly the entire degree of that
polynomial. A recursive algorithm that charges the largest degree to
every column can lose the same factor it set out to save.

\Needspace{8\baselineskip}
\subsection{Related approaches and the tradeoff}\label{sec:related}
Harvey's recursive updates for matching and matroid
problems~\cite{Harvey}, extended to linear matroid parity by Cheung,
Lau and Leung~\cite{CLL}, provide a precedent for restricting work to
the part of a matrix still under consideration. Over a rational
function field the analogue of an inverse can accumulate large
denominators. We work in coordinates given by a
\emph{polynomial basis for the kernel of the fixed rows}. The common
determinant factor introduced by this restriction need never be
computed. Shifted kernel bases and multiplication with uneven degrees,
as in Zhou, Labahn and Storjohann~\cite{ZLS} and Labahn, Neiger and
Zhou~\cite[Theorems~2.1 and~2.5]{LNZ}, suggest how to control the cost. Our implementation
only needs a basis over the fraction field and an upper bound on its
total shifted degree.

One might try to make the optimum unique by isolation~\cite{MVV}.
For example, perturb each weight to $Mw_e+\varepsilon_e$ with
$\varepsilon_e\in\{1,\ldots,2N\}$. Taking $M>2N^2$ preserves every
strict comparison of original integer scores. In a polynomial
encoding this direct implementation inflates the degrees even for
unit weights. Our labels enter the \emph{coefficients} instead.
Their role is to prevent complete cancellation at the optimum, and
ties may persist throughout the search.

Weighted graph matching admits specialized algebraic recovery
techniques~\cite{CGS}. For exact matching and linear matroid parity,
Sato and Yamaguchi~\cite{SY} use a matrix pencil to test many target
values at once and study construction separately. Our comparison
requires an \emph{extremal} coefficient. For instance, two elements
of unit weight can produce $(1-z^2)^2$, with the exponent recording
twice the omitted profit (Section~\ref{sec:count}). Its $z^2$
coefficient over $\mathbb Q$ is nonzero, although it is impossible
to omit exactly one element.

Weight-independent algorithms address a different regime. Iwata and
Kobayashi~\cite{IK} give a weighted linear matroid parity algorithm.
For explicitly listed even delta-matroid constraints, Kolmogorov's
preprint~\cite{Kolmogorov} treats a weighted edge constraint problem
that includes two constraints joined by parallel edges. A list may
have exponential size in the order of a matrix.

\lead{Choosing a method for projected inputs}
Both algorithms below return the public set and both private witnesses
on success. Write $m=N+|X_1|+|X_2|+1$ for both rows. This is the size
called $N$ in~\cite{Matoya}.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Method & Weights & Operation bound\\
\midrule
Deterministic~\cite[Thm.~1.1]{Matoya} & Ordered field & $O(m^5)$\\
Randomized, Corollary~\ref{cor:projected} & Signed integers &
$\softO(m^{\omega-1}(m+\sum_{e\in E}|w_e|))$\\
\bottomrule
\end{tabular*}
\end{center}
The first method requires alternating matrices, certifies infeasibility
on failure and uses $O(m^3)$ words. The second allows a nonzero diagonal
in characteristic two. Its nonuniform path bound approaches the cost of
matrix multiplication for small average weight magnitude. It gives no
space bound. A feasible input can yield a suboptimal witness or $\fail$,
as the triangle in Section~\ref{sec:idea} and its full enumeration
in Section~\ref{sec:proof} illustrate for one trial.

The next section gives the search idea with three vertices.
Sections~\ref{sec:polar}--\ref{sec:recover} prove it for a fixed
labeling and count the successful labelings.
Section~\ref{sec:projected} handles private coordinates.
The remaining sections construct the polynomial operations, simulate
the labels over the input field, and account for the program.
\section{How a value encoding can guide a search}\label{sec:idea}

\subsection{Two tied solutions and one bad label}
Return to the triangle with weights $(3,2,2)$. On both sides take
\[
 A_1=A_2=
 \begin{pmatrix}0&1&1\\-1&0&1\\-1&-1&0\end{pmatrix},
 \qquad \widehat S_1=\widehat S_2=\varnothing.
\]
Write $12$ for $\{1,2\}$ and similarly for other pairs. The feasible
sets are $\varnothing,12,13,23$. Charge a \emph{loss} for each omitted
vertex. The four losses are $7,2,2,3$, respectively. Attach a field
label $\alpha_i$ to the omission of $i$, put $d_i=\alpha_i z^{w_i}$,
and let $D=\diag(d_1,d_2,d_3)$. Direct expansion gives
\begin{equation}\label{eq:triangle}
 \det\begin{pmatrix}A_1&D\\-D&A_2\end{pmatrix}
 =\bigl(d_1d_2d_3-d_1-d_2-d_3\bigr)^2 .
\end{equation}
The terms $-d_3$ and $-d_2$ record the omissions in $12$ and $13$.
They occur at the same degree. The coefficient of $z^4$ is
$(\alpha_2+\alpha_3)^2$. It can vanish even though both optimal
minors are nonsingular. Over $\F_7$, exactly $7^2\cdot6=294$ of the
$343$ labelings retain degree four. For each fixed $\alpha_2$, just
one choice of $\alpha_3$ is bad, irrespective of $\alpha_1$.

Let $\ord$ denote the least exponent with nonzero coefficient, with
$\ord(0)=\infty$. To force vertex~1 in, set $d_1=0$. To force it out,
keep only the part of degree two in $d_1$, including the factor $d_1^2$.
The two determinants are $(d_2+d_3)^2$ and $d_1^2(d_2d_3-1)^2$.
Choose the smaller order. Figure~\ref{fig:triangle} traces the
consequence of this rule on two tapes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
   every node/.style={font=\small},
   edge/.style={draw=hair,line width=.7pt},
   follow/.style={draw=sea,line width=1.15pt,-{Stealth[length=4.3pt]}},
   state/.style={inner sep=3pt,rounded corners=2pt,fill=black!3},
   choice/.style={state,fill=sea!8,text=sea}]
\foreach \off/\lab/\rootval/\inval/\answer in
 {0/{(1,1,1)}/4/4/{12\text{ or }13},7.35/{(1,1,-1)}/6/{\infty}/{23}} {
 \begin{scope}[shift={(\off,0)}]
 \node[text=ink,font=\small\bfseries] at (0,0) {Labels $\lab$};
 \node[state] (root) at (0,-.68) {Free\quad $\ord=\rootval$};
 \ifdim\off pt=0pt
   \node[choice] (l) at (-1.58,-1.89) {In $1$\quad $\ord=\inval$};
   \node[state] (r) at (1.58,-1.89) {Out $1$\quad $\ord=6$};
   \draw[edge] (root.south) -- (r.north);
   \draw[follow] (root.south) -- (l.north);
   \node[anchor=north,text=sea] at (0,-2.35) {Finish with $\answer$ of weight $5$};
 \else
   \node[state] (l) at (-1.58,-1.89) {In $1$\quad $\ord=\inval$};
   \node[choice] (r) at (1.58,-1.89) {Out $1$\quad $\ord=6$};
   \draw[edge] (root.south) -- (l.north);
   \draw[follow] (root.south) -- (r.north);
   \node[anchor=north,text=sea] at (0,-2.35) {Finish with $\answer$ of weight $4$};
 \fi
 \end{scope}
}
\draw[hair] (3.675,.11)--(3.675,-2.78);
\end{tikzpicture}
\caption{The same decision rule over $\F_7$. Arrows mark the chosen
branch. With the first labeling the next comparison is a tie, so
either optimum remains available. With the second, the lowest term
has canceled before the first decision. Soundness survives.}
\label{fig:triangle}
\end{figure}

This calculation suggests a tempting but incorrect shortcut. Adding the two forced determinants misses a mixed term, visible
already in the square in~\eqref{eq:triangle}. If its order could be strictly smaller than
both endpoint orders, the free state could promise a value that neither
branch could realize. The key to recovery is ruling out that event.

\subsection{Two invariants, one for decisions and one for speed}

\lead{An order that can only improve}
Give every element two rows. Each pair can be in, out, or free. With
all other decisions frozen, varying the remaining label $x$ gives
\[
 q(x)=a+bx+dx^2,\qquad
 \underbrace{b^2=4ad}_{\text{polar identity}}
 \quad\Longrightarrow\quad
 \min\{\ord(a),\ord(dx^2)\}\le\ord(q(x)).
\]
Here $a$ and $dx^2$ are precisely the two forced determinants.
The relation follows by looking at two coordinates of a kernel.
It continues to hold in characteristic two, where the mixed term
vanishes. Even after many decisions, at least one endpoint has order
no larger than the current order. A fully decided nonzero determinant
certifies feasibility and has order exactly twice the loss. Hence a
\emph{single} event, survival of the optimum order at the root, suffices
for every subsequent decision. No isolation of an optimum is required.

\lead{An order difference that does not change}
The preceding rule still appears to require two large determinants per
decision. Suppose only $k$ elements can currently change. Stack all
fixed rows into $G$, and write $H$ for the remaining $2k$ rows. If
the full matrix is nonsingular for at least one choice, the kernel of
$G$ has dimension $2k$. For a basis $W$ of this kernel there is a
nonzero scalar function $\gamma$, independent of $H$, with
\[
      \det(HW)=\gamma\,\det\begin{pmatrix}G\\ H\end{pmatrix}.
\]
The two orders in any comparison move by the \emph{same} amount.
It is therefore safe to forget $G$ and to work on $2k$ columns. In
particular, the compressed matrix need no longer resemble the original
skew-symmetric representation.

\lead{Why the traversal is asymmetric}
Bisect the undecided elements into $L$ and $R$
(Figure~\ref{fig:split}). First freeze $R$ in
its free state, compress, and decide $L$. Then return to the parent's
coordinates, freeze $L$ at its chosen endpoints, compress afresh and
decide $R$. Solving the two halves independently would recreate the
triangle's compatibility problem. Only the decisions on $L$ cross from
the first call to the second. The compressed coordinates do not.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 every node/.style={font=\small},
 cell/.style={minimum width=2.6cm,minimum height=.66cm,inner sep=1pt},
 flow/.style={draw=muted,line width=.7pt,-{Stealth[length=4.5pt]}},
 carry/.style={draw=sea,line width=.9pt,-{Stealth[length=4.5pt]}}]
 \node[cell,fill=ink!7] (l) at (-1.31,0) {$L$ free};
 \node[cell,fill=ink!7] (r) at (1.31,0) {$R$ free};
 \node[cell,fill=sea!9,text=sea] (a) at (-4.95,-1.85) {Decide $L$};
 \node[cell,fill=black!5] (b) at (-2.33,-1.85) {$R$ frozen free};
 \node[cell,fill=black!5] (c) at (2.33,-1.85) {$L$ fixed};
 \node[cell,fill=sea!9,text=sea] (d) at (4.95,-1.85) {Decide $R$};
 \draw[flow] (l.south) -- (-3.63,-1.44);
 \draw[flow] (r.south) -- (3.63,-1.44);
 \node[anchor=east,text=muted] at (-3.17,-.84) {$1.\ \ker G_R$};
 \node[anchor=west,text=muted] at (3.17,-.84) {$2.\ \ker G_L$};
 \draw[carry] (a.south) -- (-4.95,-2.75) -- (2.33,-2.75) -- (c.south);
 \node[fill=white,text=sea] at (-1.32,-2.75) {membership bits on $L$};
\end{tikzpicture}
\caption{Each arrow from the parent starts a new restriction of its
columns. Gray rows determine the kernel and disappear from the
child. The horizontal arrow imposes the order of the recursive calls.}
\label{fig:split}
\end{figure}

The cost argument will attach a degree allowance to each column.
Compression never increases the sum of the allowances in either
child. Charging every square product of size $b=O(N)$ at a common
rate $O(N^{\omega-2} b^2)$ will give a local budget of
$\softO(N^{\omega-2} k\Lambda)$ for $k$ remaining pairs. Even if
both children inherit the full allowance, the sizes $k$ at a fixed
depth sum to $N$.
This is where the factor of $N$ in repeated optimization disappears.

\lead{What a trial actually computes}
Sample the labels once. Test whether the all-free matrix has full
rank over the rational function field. A failed test ends this
trial. On success, run the two recursive calls of
Figure~\ref{fig:split} down to single pairs, where only two
$2\times2$ determinants remain to compare. Decode the membership
bits and score the resulting set with the original weights. Keep
the best answer across independent trials. The large determinant
and the unknown optimum order are used to prove that this procedure
works. Neither appears as an input to a decision.
\section{A determinant with two rows per decision}\label{sec:polar}

\subsection{Signed weights and twists}
Let $H_-=\{e:w_e<0\}$ and set
\[
 X=Z\dt H_-,\qquad S_i=\widehat S_i\dt H_-,\qquad
 \rho_e=|w_e|,\qquad L(X)=\sum_{e\notin X}\rho_e .
\]
Then $Z\dt\widehat S_i=X\dt S_i$ and
\begin{equation}\label{eq:loss}
 w(Z)=\sum_e\max(w_e,0)-L(X).
\end{equation}
Thus the problem is to minimize loss. We call $X$ feasible in these
coordinates if $X\dt H_-$ is common feasible. In particular, keeping a
negative-weight coordinate in $X$ means omitting it from the answer.

Work over a field $\K$ containing $\F$ and choose labels
$\alpha:E\to\K$. Only the proof will need arbitrary extensions.
On two copies of $E$ take $A=A_1\oplus A_2$. Let $P$ be the diagonal
indicator of $S_1\sqcup S_2$ and $\bar P=I-P$. Define
\begin{equation}\label{eq:polar}
 U=\bar P A+P,\qquad V=P A+\bar P,\qquad
 U\tr V+V\tr U=A\tr+A=0 .
\end{equation}
At a twisted coordinate the roles of the matrix row and the identity
row are exchanged. The last equality uses $P\bar P=0$. It is the
feature of the representation that the decision rule will use.

Write $U_e,V_e$ for the two rows with index $e$, first copy followed
by second copy. Define $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
and let $Y$ act by $d_eJ$ on each such pair, where
$d_e=\alpha_e z^{\rho_e}$. For a state
$\sigma\in\{\ke,\dr,\fr\}^E$ put
\begin{equation}\label{eq:pick}
 D_\sigma=\det\pick_\sigma(U,YV),\qquad
 (\pick_\sigma(U,YV))_e=
 \begin{cases}
     U_e             &\sigma_e=\ke,\\
     d_eJ V_e        &\sigma_e=\dr,\\
     U_e+d_eJ V_e    &\sigma_e=\fr .
 \end{cases}
\end{equation}
The notation $\pick$ will also apply to any pair of row arrays of
the same shape. The all-free state is $*$, and the state with exactly
$X$ in and all other indices out is denoted by $[X]$. With no twists
after the sign change, $D_*$ has the block form in~\eqref{eq:triangle}.
For alternating inputs this is closely related to the weighted
Pfaffian construction of Koana and Wahlstr\"om~\cite[Section~4.3]{KWfull}.
Working with the determinant lets us admit nonzero diagonal entries
in characteristic two.

\begin{lemma}[Terminal states]\label{lem:terminal}
For every $X\subseteq E$,
\begin{equation}\label{eq:terminal}
 D_{[X]}=z^{2L(X)}\prod_{e\notin X}\alpha_e^2
       \cdot\det A_1[X\dt S_1]\cdot\det A_2[X\dt S_2].
\end{equation}
\end{lemma}
\begin{proof}
Factor $d_eJ$ out of each out pair, contributing $d_e^2$ even when
$d_e=0$. On side $i$ the remaining rows come from $A_i$ exactly on
$X\dt S_i$. Every other row is a row of the identity. Expanding along
those rows deletes the same row and column indices, with positive
sign. The two sides now give the displayed minors.
\end{proof}

\subsection{A local quadratic identity}
For $0\ne f\in\Rpol$ write $\ord(f)=\min\{i:[z^i]f\ne0\}$ and
$\ord(0)=\infty$. Orders add under multiplication, and addition
cannot lower the smaller order. We use $\ord$ on polynomials only.

\begin{lemma}[Two rows]\label{lem:two}
Fix the states and labels away from $e$. Leave $e$ free and vary its
label $x$. The resulting determinant is a formal polynomial
$q(x)=a+bx+dx^2$ over $\Rpol$. Its constant term $a$ is the in
determinant, and $dx^2$ is the out determinant at label $x$. Moreover
\begin{equation}\label{eq:quad}
                      b^2=4ad .
\end{equation}
\end{lemma}
\begin{proof}
The description of the terms follows by multilinearity in the two
rows. Place the remaining $2N-2$ rows in a matrix $G$. If they are
dependent over $\Lrat$, every coefficient vanishes. Otherwise choose
two columns $W$ forming a basis of $\ker G$ and adjoin them to a
right inverse of $G$. The resulting change of columns is invertible.
Expansion against the identity rows in the transformed $G$ shows
that, up to a common nonzero factor in $\Lrat$, the determinant is
\[
             \det(B+xz^{\rho_e}JC),\qquad
             B=U_eW,\quad C=V_eW .
\]
For $f\ne e$ the two matrices $U_fW,V_fW$ satisfy a relation
$sU_fW+tJV_fW=0$ for scalars $s,t$ not both zero. Indeed these are
the rows of $GW=0$, and a frozen zero pair would violate full row
rank. If $s=0$ then $V_fW=0$. Otherwise substitute
$U_fW=-(t/s)JV_fW$. In either case
\[
              (U_fW)\tr V_fW+(V_fW)\tr U_fW=0 .
\]
Summing the contributions in $W\tr(U\tr V+V\tr U)W=0$ leaves just
$B\tr C+C\tr B=0$.

Set $T=B\tr C$. In $\det(B+yJC)$ the middle coefficient is
$\beta=T_{21}-T_{12}$ and the extreme coefficients are $\det B,\det C$.
Consequently
\[
 \beta^2-4\det B\det C
 =(T_{12}+T_{21})^2-4T_{11}T_{22}=0 .
\]
Indeed the off-diagonal sum vanishes and $2T_{ii}=0$. This also
covers characteristic two. Substitution of $y=xz^{\rho_e}$ and a
common rescaling preserve the identity, which holds back in $\Rpol$.
\end{proof}

\begin{corollary}[A safe endpoint]\label{cor:safe}
If $\sigma_e=\fr$ and $\sigma^+,\sigma^-$ force $e$ in and out, then
\begin{equation}\label{eq:safe}
    \min\{\ord D_{\sigma^+},\ord D_{\sigma^-}\}\le\ord D_\sigma .
\end{equation}
Every state of finite order has a feasible completion $X$ with
$2L(X)\le\ord D_\sigma$. In particular, if a feasible set exists and
$r=2\min_X L(X)$ over feasible $X$, all orders are at least $r$,
strictly so for states admitting no optimal completion.
\end{corollary}
\begin{proof}
Since $(bx)^2=4a(dx^2)$, the order of $bx$ is at least the smaller
endpoint order. This includes the case of a zero product, when
$bx=0$. Apply the order inequality for sums to $q(x)$ and repeat,
always choosing a smaller-order endpoint. At a terminal state use
Lemma~\ref{lem:terminal}. An infinite order satisfies every claimed
lower bound automatically.
\end{proof}

\subsection{Counting labelings before the search}\label{sec:count}
Call a labeling \emph{good} if $\ord D_*=r$. The count below is useful
even when many optimal solutions tie or some weights are zero. It
also explains why the triangle loses only one of seven choices.

\begin{proposition}[Good labelings]\label{prop:count}
Let $\Omega$ be a nonempty set of $Q$ distinct field elements. Choose
an inclusion-minimal feasible minimizer $X_*$ of $L$, and write
$k=|X_*|$. At least
\begin{equation}\label{eq:count}
                   Q^k(Q-1)^{N-k}
\end{equation}
of the $Q^N$ labelings in $\Omega^E$ are good.
\end{proposition}
\begin{proof}
Start at $[X_*]$ with all out labels provisionally set to $1$, which
need not belong to $\Omega$. Its order is $r$. Release the in
coordinates one at a time, allowing any label from $\Omega$. At such
a release the in endpoint has order $r$. With the current coordinate
out at label $1$, any completion is a proper subset of $X_*$, so the
out coefficient $d$ has order strictly greater than $r$ by
Corollary~\ref{cor:safe}. Equation~\eqref{eq:quad} gives
$\ord b>r$. Hence every choice of label preserves order $r$. This
accounts for $Q^k$ choices. Minimality is what makes the argument
work even for a zero-weight coordinate.

Now release the remaining coordinates, which were forced out. For
every successful prefix the current out determinant is $d$ of order
$r$, and $\ord a,\ord b\ge r$. Thus
\[
 [z^r]q(x)=A+Bx+Dx^2,\quad D\ne0,\qquad B^2=4AD ,
\]
where the last relation is the coefficient of $z^{2r}$ in
\eqref{eq:quad}. This quadratic has at most one distinct root in any
field. Two distinct roots $u,v$ would give $D^2(u-v)^2=0$ by
factorization. At least $Q-1$ choices therefore extend each prefix.
The release order is fixed, and different prefixes stay distinct.
Multiplying the counts proves~\eqref{eq:count}.
\end{proof}

For the triangle $k=2$ and $Q=7$ the lower bound is attained. More
generally, uniform independent labels give failure probability at most
$1-(1-1/Q)^{N-k}\le(N-k)/Q$. This is a bound on a single polynomial
at the start of the trial. It incurs no union bound over the states
visited by the algorithm.

\lead{Why a minimal optimum}
Take $A_1=A_2=J$ with no twists and both weights zero. The empty
set and the full set are optimal, but
$D_*=(1-\alpha_1\alpha_2)^2$ vanishes at $(1,1)$. Using the full
set in~\eqref{eq:count} would predict that every labeling is good.
Taking the empty set, as required by minimality, avoids this
contradiction. The algorithm never has to find $X_*$ in advance.
With unit weights and both labels set to one, the same instance
gives $D_*=(1-z^2)^2$. The middle term is a cross term between
the two feasible sets, whose losses are two and zero.
\section{Blockwise recovery}\label{sec:recover}

For two $2k\times2k$ polynomial matrices $B,C$ whose rows are paired,
write $\psi(\sigma)=\ord\det\pick_\sigma(B,C)$. Our recursive
precondition is the conjunction of
\[
    \psi(*)<\infty,\qquad
    \min\{\psi(\sigma^+),\psi(\sigma^-)\}\le\psi(\sigma)
    \quad\text{for every state and every free pair.}
\]
We call such an input \emph{ready}. The second condition concerns
all states, including ones that will never be visited. This makes it
possible to pass it to a child without reconstructing the polar identity.

\subsection{Removing fixed rows}
A kernel call on an $r\times b$ polynomial matrix $G$, $r\le b$,
fails exactly if $G$ lacks full row rank over $\Lrat$. On success it
returns a $b\times(b-r)$ polynomial matrix $W$ whose columns form a
basis of $\ker G$ over $\Lrat$. Section~\ref{sec:kernel} constructs
such a routine with a degree guarantee. In particular, it is immaterial
whether every \emph{polynomial} vector of the kernel is a polynomial
combination of these columns.

\begin{lemma}[Compression]\label{lem:compress}
If $G$ has full row rank and $W$ is as above, let $H$ range over all
$(b-r)\times b$ polynomial matrices. The two functions
\[
   p(H)=\det\begin{pmatrix}G\\ H\end{pmatrix},
   \qquad q(H)=\det(HW)
\]
vanish on the same arguments. For all $H,H'$,
$\ord p(H)\le\ord p(H')$ if and only if
$\ord q(H)\le\ord q(H')$.
\end{lemma}
\begin{proof}
Take a right inverse $T$ of $G$ over $\Lrat$. Then $[T\ W]$ is
invertible, as is seen by multiplying a dependence by $G$. We have
\[
 \begin{pmatrix}G\\ H\end{pmatrix}[T\ W]
       =\begin{pmatrix}I&0\\ HT&HW\end{pmatrix}.
\]
Thus $q(H)=p(H)\det[T\ W]$ in $\Lrat$, proving the zero assertion.
For an argument $H_0$ with $p(H_0)\ne0$, cross multiplication gives
$q(H)p(H_0)=p(H)q(H_0)$ in $\Rpol$. Take orders and cancel the same
finite offsets for $H$ and $H'$. Such an $H_0$ exists by extending
the independent rows, or one can simply take the known nonsingular
state at each use. Row permutations contribute only a unit.
\end{proof}

Fix some pairs in any states and make their rows $G$. If leaving
the other pairs free gives a nonsingular square matrix, $G$ has full
row rank. The remaining candidates satisfy
\[
 \pick_\sigma(B',C')W=\pick_\sigma(B'W,C'W)
\]
by rowwise linearity. Hence the compression lemma transfers both
parts of readiness to the smaller problem. For the second part, fix
an arbitrary child state and transfer the better endpoint comparison
from its extension in the parent.

\begin{procedure}{alg:recover}{\alg{Recover}$(B,C,s)$ on $k\ge1$ ready pairs}
\item If $k=1$, form the two $2\times2$ determinants. Scan their
coefficients from degree zero. Choose in if $\ord\det B\le\ord\det C$
and out otherwise.
\item Partition the pairs into $L,R$ of sizes $\floor{k/2},\ceil{k/2}$.
Subscripts below restrict rows and retain every parent column.
\item $(W_R,s_L)\gets\alg{Kernel}(B_R+C_R,s)$.
\item $u\gets\alg{Recover}(B_LW_R,C_LW_R,s_L)$.
\item In the parent, set $G_L\gets\pick_u(B_L,C_L)$.
\item $(W_L,s_R)\gets\alg{Kernel}(G_L,s)$.
\item $v\gets\alg{Recover}(B_RW_L,C_RW_L,s_R)$. Return $(u,v)$.
\end{procedure}

Here $s$ and the returned shifts bound column degrees. They affect
cost only. The body uses no determinant of order greater than two
as a decision oracle.

\begin{lemma}[Recovery]\label{lem:recover}
Algorithm~\ref{alg:recover} never encounters kernel failure on a ready
input and returns a terminal state $\tau$ with $\psi(\tau)\le\psi(*)$.
\end{lemma}
\begin{proof}
For $k=1$ the endpoint inequality suffices. For larger $k$ the first
call freezes $R$ free, with the all-free state as nonsingular witness.
The preceding argument gives a ready left child. By induction and
Lemma~\ref{lem:compress}, $\psi(u,*)\le\psi(*,*)<\infty$.
This is exactly the witness required to freeze $L$ at $u$. The right
child is ready in turn and gives $\psi(u,v)\le\psi(u,*)$. The two
halves are strictly smaller, so the induction terminates.
\end{proof}

\lead{Why absolute orders would be misleading}
In the direct two-pair representation put $A_1=J$, $A_2=0$, with
empty twists and unit weights and labels. Order columns by pair.
The second pair free and a possible kernel are
\[
 G_R=\begin{pmatrix}-1&0&0&z\\0&0&-z&0\end{pmatrix},
 \qquad W_R=\begin{pmatrix}0&z\\1&0\\0&0\\0&1\end{pmatrix}.
\]
The compressed in candidate for the first pair is zero and the out
candidate is $\diag(z,-z^2)$. Its order is three, whereas the
corresponding parent determinant has order four. Dividing the local
order by two would give a meaningless loss. The comparison correctly
selects out. Back in the parent, the third and fourth unit columns
span the kernel of the fixed first pair. They give the second pair
the choices $0,zJ$ and hence the empty answer.

\subsection{Starting a trial without spreading a large weight}
The matrix $YV$ in~\eqref{eq:pick} is convenient for the proof but a
single large $\rho_e$ could impose a large degree on many columns.
We instead use $4N$ columns and the three row arrays
\begin{equation}\label{eq:wide}
            G=[I\ {-V}],\qquad B_0=[0\ U],\qquad C_0=[Y\ 0] .
\end{equation}
The determinant obtained by stacking $G$ above
$\pick_\sigma(B_0,C_0)$ equals $D_\sigma$, by eliminating the first
block column using $I$. The first $2N$ columns now have degree
bounds $\rho_e$ twice per element, and the other $2N$ have bound
zero. The total is $2\sum_e\rho_e$. Using a constant basis
$\left(\begin{smallmatrix}V\\I\end{smallmatrix}\right)$ would
undo this advantage. The shifted kernel routine preserves it.

\begin{procedure}{alg:trial}{\alg{Trial}$(A_1,A_2,\widehat S_1,\widehat S_2,w,\alpha)$ for $N>0$}
\item Normalize signs by~\eqref{eq:loss}. Form the row arrays
in~\eqref{eq:wide} with the indicated shift $s_0$.
\item $(W,s)\gets\alg{Kernel}(G,s_0)$. Set $B\gets B_0W$, $C\gets C_0W$.
\item Run $\alg{Kernel}(B+C,s)$. If it fails, return $\fail$.
\item Interpret $\alg{Recover}(B,C,s)$ as a set $X$. Return $X\dt H_-$.
\end{procedure}

\begin{proposition}[Fixed labels]\label{prop:fixed}
The trial returns $\fail$ exactly when $D_*=0$. Every returned set
is feasible and satisfies $2L(X)\le\ord D_*$. In particular, a good
labeling yields an optimum.
\end{proposition}
\begin{proof}
The first kernel has full row rank input because of $I$. The next
test is on a square matrix, so success means a zero-dimensional
kernel over $\Lrat$. By Lemma~\ref{lem:compress} this is equivalent
to $D_*\ne0$. The endpoint inequalities of Corollary~\ref{cor:safe}
then transfer to $B,C$. Apply Lemma~\ref{lem:recover} and transfer
the resulting comparison back. Lemma~\ref{lem:terminal} and
\eqref{eq:loss} finish the argument. If no feasible set exists,
Corollary~\ref{cor:safe} forces $D_*=0$ for every labeling.
\end{proof}
\section{Private indices and a shared parity bit}\label{sec:projected}

A projected input has disjoint public and private index sets
$E,X_1,X_2$. The presentation on side $i$ has indices $E\sqcup X_i$.
The objective only charges $Z\subseteq E$, but an answer must give
$U_i\subseteq X_i$ with $Z\sqcup U_i$ feasible on side $i$. Simply
padding each matrix by zeros on the other side's private indices
would force those indices out. Even a padding block accepting every
even-sized set could incorrectly couple the two witnesses. One
shared bit suffices to make the two parity requirements agree.

\begin{corollary}[Projected intersection]\label{cor:projected}
In the model of Theorem~\ref{thm:main}, put
$m=N+|X_1|+|X_2|+1$ and $\Lambda_m=m+\sum_{e\in E}|w_e|$. There is
a program returning $Z,U_1,U_2$ as slices of a single answer, or
$\fail$. Its success probability is at least $1-(m+1)^{-c}$ and its
cost on every tape is at most $\costB(m,\Lambda_m)+6m$. Every triple
returned is feasible, and on infeasible inputs it always returns
$\fail$.
\end{corollary}
\begin{proof}
Adjoin one index $h$. Give all private indices and $h$ weight zero.
On side $i$ use the original block $A_i$ and a disjoint padding block
on $X_{3-i}\sqcup\{h\}$. Extend the twist by $h$ if and only if
$|\widehat S_i|$ is odd.

If $1=-1$ in the field, use the identity as padding. It satisfies the
transpose promise in this characteristic and accepts every subset.
Otherwise order the padding indices and put $1$ strictly above the
diagonal, $-1$ below and $0$ on it. Every even principal minor is one.
Indeed the first two indices of a nonempty even selection give the
pivot $J$. Its two rows to the remaining indices are identical, so
the Schur correction is zero. Deleting the pair proves the assertion
by induction.

Every common set restricts to a feasible triple by block
diagonality. Conversely, given a feasible triple, choose the bit
$\eta$ of $h$ as
\[
      \eta\equiv |Z|+|U_1|+|U_2|\pmod 2.
\]
In characteristic different from two, a nonsingular skew-symmetric
matrix has even order, by taking the determinant of its negative
transpose. Thus $|Z|+|U_i|\equiv|\widehat S_i|\pmod 2$ on each side.
The padding minor on side $i$ has parity
$|U_{3-i}|+\eta+|\widehat S_i|\equiv0$. Both padding minors are
therefore nonsingular. In characteristic two the chosen bit works
without the parity argument. Since the two directions preserve weight,
the conclusion follows from one call to Theorem~\ref{thm:main}.

For the cost, all padded matrix positions are fixed aliases of an
original entry or of $0,1,-1$. The field is fixed by the program, and
$-1$ is formed once at cost four. A parity scan of $a$ twist bits
takes $3a+1$ steps, one initialization and a read, comparison and
write per bit. The two scans and the subtraction cost
$4+3(N+|X_1|)+1+3(N+|X_2|)+1\le6m$. The base program already emits
the tagged membership bits, so the three indicated slices need no
further search.
\end{proof}

The padding construction keeps the given representations. It does
not require a preliminary random compression of either private set.
In particular, the success bound refers to the entire computation,
including retrieval of both private witnesses.
\subsection{A row witness for a collection of independent pairs}\label{sec:pairs}
Here is a consequence of the projected formulation. Let $D$ have
$r$ rows and $2q$ columns, grouped into $q$ prescribed pairs with
integer profits $v_i$. We want a maximum-profit collection of pairs
whose combined columns are independent. An optimum need not span
all the rows. Use the columns as public indices, the rows as private
indices on the first side, and no private indices on the second.
Both twists are empty. Take
\[
         A_1=\begin{pmatrix}0&D\tr\\-D&0\end{pmatrix},
         \qquad A_2=\bigoplus_{i=1}^q J .
\]
A principal submatrix of $A_1$ on public columns $Z$ and private
rows $U$ can be nonsingular only if $|Z|=|U|$, by the dimensions
of its two off-diagonal blocks. In that case its determinant is
$\det(D[U,Z])^2$, where $D[U,Z]$ denotes the indicated row and
column restriction. Thus an extension exists exactly when the
chosen columns are independent. The second matrix enforces the
pairing. Give the two endpoints of pair $i$ weights $v_i,0$.

Put $m=2q+r+1$. Forming the two block matrices costs $O(m^2)$
individual operations. Corollary~\ref{cor:projected} gives a search
bound of
$\softO(m^{\omega-1}(m+\sum_i|v_i|))$ and returns the row set $U$
of a nonsingular minor along with the pairs. This specialization
does not exploit a small ratio $r/q$.

For example, take the pairs of columns
$(e_1,e_2),(e_3,e_1),(e_2,e_2)$ in three dimensions with profits
$5,8,13$. The most valuable pair is dependent, and two complete
pairs would need four independent columns. The second pair wins.
The private witness consists of rows $1,3$, on which its two columns
form a permutation matrix.
\section{What an operation means}\label{sec:program}

We now construct the algebraic routines used above. It is useful to
separate the proof of a bound from the definition of what is counted.
In particular, a kernel, a polynomial, an extension-field element and
a set each require many scalar cells.

\subsection{From pseudocode to a charged path}
The input consists of individually addressable field entries, two
membership arrays, a signed weight array and a tape of independent
fair bits. A field source is a single input cell, a previously produced
scalar, or $0$ or $1$. A field program has three constructors. A
\emph{calculation} reads its operands, performs one of the operations
below, writes a fresh cell and continues. A \emph{test} reads one
source and branches on zero. A \emph{leaf} specifies a fixed result
for that branch. In particular it cannot invoke a function of the
unexamined input.

\begin{center}
\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Instruction & Charged steps & Cost\\
\midrule
Copy & read, write & $2$\\
Add, subtract, multiply & two reads, arithmetic, write & $4$\\
Divide & two reads, zero test, possible division, write & $4$ or $5$\\
Test & read, compare with zero & $2$\\
Discrete question & read one bit or weight, compare & $2$\\
\bottomrule
\end{tabular*}
\end{center}

Division at zero writes zero. Sets at the input and output are
membership arrays. A discrete question tests one twist bit, one tape
bit, or equality of one weight to a specified integer. The separate
initial size scan and final selection use single weight operations,
tests and cell accesses. No operation encodes a string of answers in
an integer or compares a vector in one step.

The interpreter returns a value and a cost. Sequential composition
of $(v,a)$ with $f$ evaluates $(u,b)=f(v)$ and returns $(u,a+b)$.
Only the chosen continuation is run. The cost is obtained by this
recursion on the instructions, with no user-supplied charge in a
program node. The program is unrolled along each branch. Thus a
fixed permutation, submatrix, coefficient window or zero-padding
specifies addresses for future reads and need not be copied into a
new array. A data-dependent permutation can be fixed only after the
branch has established the information on which it depends. This
is exactly where nonuniformity enters, including the choices of
pivot order and shifts. There is no search oracle for the permutation.

\lead{Upper bounds used during construction}
During the proof count a scalar calculation or field test as one
\emph{node}. A plan records the inputs still consistent with the
branch and the scalar quantities already available. For every
available quantity there must be one source, valid on \emph{all}
those inputs. An arithmetic step adds its output to this collection.
A test requires proofs for both continuations. Bounds may be
increased by an inequality. Induction on the plan produces an actual
program, with cost at most five times the raw node count. In that
induction a scalar equality valid on the entire branch can reuse a
source. It cannot branch on an untested equality. This distinction
allows proofs by ordinary matrix identities without assigning a cost
of one to matrix operations.

\subsection{The single multiplication hypothesis}\label{sec:prices}
For $N\ge1$ put
\begin{equation}\label{eq:price}
 R=\ceil{C(40N)^{\omega-2}}+1,\qquad D=32\Lambda,\qquad
 \lambda(a)=\ceil{\log_2 a}+1\quad(a\ge1).
\end{equation}
In intermediate plans only, allow a square product of order
$1\le b\le40N$ at a budget of $Rb^2$ nodes. This allowance is
eliminated before execution. Indeed, $Cb^\omega\le Rb^2$. Reflecting
a concrete multiplication program into a plan costs at most its
path bound in nodes, since each nonterminal instruction costs at
least one and the output sources are available at its leaves. The
hypothesis requires the complete product on \emph{every} pair of
matrices. A call over another field will be simulated using products
over $\F$ in Section~\ref{sec:fields}.

For completeness, entrywise dot products cost at most
$(2b+1)b^2\le3b^3$ nodes. Allowing five steps per node and two to copy
each output proves the constant $17$. For Strassen's recursion on
order $2^j$, an upper bound $T_j$ satisfies
\[
 T_0=2,\qquad T_{j+1}=7T_j+26\cdot4^j,\qquad
 T_j+9\cdot4^j\le11\cdot7^j .
\]
In fact, for block rows $(A,B),(C,D')$ and $(E,F),(G,H)$, take the
seven products with left and right factors
\[
 \begin{array}{c|ccccccc}
 i&1&2&3&4&5&6&7\\ \hline
 L_i&A+D'&C+D'&A&D'&A+B&C-A&B-D'\\
 R_i&E+H&E&F-H&G-E&H&E+F&G+H
 \end{array}
\]
and write $M_i=L_iR_i$. The output blocks in row order are
$M_1+M_4-M_5+M_7$, $M_3+M_5$, $M_2+M_4$, and
$M_1-M_2+M_3+M_6$, as direct expansion verifies. At most fourteen
block additions or subtractions for the inputs and three per output
block suffice.
The inequality follows by induction. Padding to the next power of two
gives $77b^{\log_2 7}$ nodes, hence the constant $5\cdot77+2=387$.

\lead{An explicit budget for polynomials}
For the polynomial routines we set
\begin{equation}\label{eq:fees}
 p=12\,000\,000\,R\bigl(\lambda(D)+1\bigr)^{23},\qquad
 f=pD\lambda(D),\qquad g=f\lambda(D).
\end{equation}
The logarithmic powers cover a direct construction over arbitrary
fields. We have made no effort to minimize these constants.
\section{A kernel routine that controls total degree}\label{sec:kernel}

A polynomial kernel computation serves two purposes here. It tests
whether fixed rows are independent, and it supplies coordinates for
later computations. The second purpose explains why ordinary
elimination over $\Lrat$ alone does not give the desired cost bound.

For nonnegative integer shifts $s,t$ on the rows and columns of a
polynomial matrix $M$ write
\begin{equation}\label{eq:shift}
 \Bound(M;s,t)
 \quad\Longleftrightarrow\quad
 M_{ij}\ne0\ \Longrightarrow\ s_i+\deg M_{ij}\le t_j
 \quad\text{for all }i,j.
\end{equation}
Write $\mass{s}=\sum_i s_i$ for the total allowance.
The relation composes under products, since intermediate shifts
cancel in each nonzero summand. It also survives row choices and
sums with the same bounds. In particular
$\Bound(B;0,s)$ and $\Bound(W;s,t)$ imply $\Bound(BW;0,t)$.

\begin{lemma}[Shifted kernel]\label{lem:ker}
Let $G$ be $r\times b$ with $1\le r\le b\le5r$,
$\Bound(G;0,s)$ and $S=\mass{s}$. Assume $10r\le40N$, $5r\le D$
and $3S+r\le D$. There is a routine with the kernel specification
of Section~\ref{sec:recover}. On success it returns $(W,t)$ with
$\Bound(W;s,t)$ and $\mass{t}\le S$. Its node budget, including on
failure, is $400fr\lambda(r)$.
\end{lemma}

We prove the lemma in three steps. The first removes one coefficient,
the second removes enough coefficients to expose exact kernel vectors,
and the last reduces the number of rows. The multiplication bounds
used in the counts are proved independently in
Section~\ref{sec:products}.

\subsection{A constant-matrix elimination}
Given an $r\times b$ field matrix $A$ and column shifts $s$, choose
pivot columns $P$ in nondecreasing shift order and construct a
$b\times r$ matrix $L$ such that
\begin{align}
 ALA&=A, & L_{i,*}&=0\quad(i\notin P),\label{eq:prof1}\\
 (LA)_{*,j}&=e_j\quad(j\in P),&
 (LA)_{ij}&=0\quad(s_i>s_j).\label{eq:prof2}
\end{align}
Here $e_j$ is a coordinate column. The pivot columns are independent
by~\eqref{eq:prof2}, and~\eqref{eq:prof1} expresses every column
through them. In particular $|P|\le r$.

For a single column scan for a nonzero entry. If there is one, put
its reciprocal in the corresponding position of the only row of
$L$, and select the column. Otherwise use zero and select nothing.
For more columns split the ordered array into balanced halves
$[A_1\ A_2]$. First obtain $L_1$ on $A_1$, then obtain $M$ on
$B=A_2-A_1(L_1A_2)$. Form
\begin{equation}\label{eq:stitch}
 H=M-(MA_1)L_1,\qquad
 L=\begin{pmatrix}L_1-(L_1A_2)H\\H\end{pmatrix}.
\end{equation}
Use the union of the two pivot sets. Since $HA_1=0$ and $HA_2=MB$,
\[
 L[A_1\ A_2]=
 \begin{pmatrix}
 L_1A_1 & (L_1A_2)(I-MB)\\
 0 & MB
 \end{pmatrix}.
\]
The diagonal blocks satisfy the ordered pivot property by induction.
The upper-right block vanishes on right pivot columns, and all left
shifts are at most every right shift. Rows away from the pivots
vanish in $L$. Finally, multiplication on the left by $[A_1\ A_2]$
recovers $[A_1\ A_2]$ using $BMB=B$.

To see the cost, let $m$ bound both initial dimensions and let
$q\le m$ be the width at a recursive call. A product with only the
outer dimension long costs at most $2Rmq$ by splitting it into
$\ceil{m/q}$ chunks, padding each to order $q$. With only the inner
dimension long the partial products must also be added, for at most
$4Rmq$. The residual $B$ thus costs at most $7Rmq$ including
$L_1A_2$, and~\eqref{eq:stitch} at most $10Rmq$ reusing that
product. At each depth the widths sum to at most $b$. The scans and
all combinations fit in $20Rmb\lambda(b)$ nodes. The order of a
known shift is fixed in the corresponding branch of the program.

\subsection{From a constant coefficient to precision \texorpdfstring{$h$}{h}}
For a positive integer $h$ we construct a square polynomial matrix
$P$ and bounds $\delta$ with
\begin{equation}\label{eq:approx}
 \begin{gathered}
 \det P\ne0,\qquad GP\equiv0\pmod{z^h},\qquad\deg P\le h,\\
 \Bound(P;s,\delta),\qquad \mass{\delta}\le S+rh .
 \end{gathered}
\end{equation}
Here $\deg P$ is the largest degree of a nonzero entry. For $h=1$
apply the preceding elimination to $A=G(0)$. For each pivot $j$ take
column $ze_j$ and increase $s_j$ by one. For every other $j$ take
$e_j-LAe_j$ and leave $s_j$ unchanged. After the pivots are ordered
first, this matrix is block triangular with diagonal blocks $zI,I$.
Its constant matrix is $I-LA$, so $A(I-LA)=0$. Equations
\eqref{eq:prof1}--\eqref{eq:prof2} give the shifted bounds.

For $h>1$ take $a=\floor{h/2}$ and $d=h-a$. Solve first to precision
$a$, obtaining $P_1,\delta_1$. The first $d$ coefficients of
$z^{-a}GP_1$ are the window of degrees $a,\ldots,h-1$ of
$(G\bmod z^h)P_1$. Solve on that window to precision $d$ with
shift $\delta_1$, obtaining $P_2,\delta$. Return $P=P_1P_2$.
Divisibility composes because $GP_1$ vanishes below $a$. Degrees
and the increases in total shift add. This proves~\eqref{eq:approx}
using only the input window below $h$.

For $b,h\le D$ and $b\le40N$, the base elimination with $m=b$,
one multiplication and the scalar updates fit in $4pb^2$ nodes.
At precision $h>1$ the two products cost at most $pb^2h$ each
by Lemma~\ref{lem:uniform}. Precision sums to at most $h$ on each
level, giving the bound $4pb^2h\lambda(h)$.

\subsection{Exposing the exact kernel}
Choose
\begin{equation}\label{eq:h}
 h=\floor{2S/r}+1,\qquad 2S\le rh\le2S+r .
\end{equation}
Partition $P=[P_0\ P_1]$ by $\delta_j<h$ and $\delta_j\ge h$, writing
$\delta_0,\delta_1$ for the corresponding subarrays and $\ell$ for
the width of $P_1$. Because $\Bound(GP;0,\delta)$, every low column
of $GP$ is at once divisible by $z^h$ and of degree less than $h$.
It is \emph{exactly zero}. The remaining columns give
\begin{equation}\label{eq:narrow}
 GP=[0\ z^h H],\qquad t=\delta_1-h,\qquad
 \Bound(H;0,t),\qquad
 \mass{\delta_0}+\mass{t}+\ell h\le S+rh .
\end{equation}
Since $\ell h\le S+rh$ and $2S\le rh$, we have $2\ell\le3r$.
Nonsingularity of $P$ over $\Lrat$ implies that $G$ has full row
rank exactly when $H$ does. Thus $\ell<r$ is a certified failure.
Otherwise $\mass{t}\le S$.

\begin{procedure}{alg:ker}{\alg{Kernel}$(G,s)$ with $r$ rows}
\item Compute $h$ by~\eqref{eq:h} and the approximation
in~\eqref{eq:approx}. Form $P_0,P_1,\delta_0,\delta_1$.
\item Form $H=z^{-h}GP_1$ and $t=\delta_1-h$. If $\ell<r$, fail.
\item If $r=1$, then $\ell=1$. Scan all coefficients of the scalar
$H$ until a nonzero one is found. Fail if there is none. Otherwise
take $T$ with one row and zero columns, and $v$ empty.
\item If $r>1$, split $H$ into balanced row blocks $H_a,H_b$.
Compute $(U,u)\gets\alg{Kernel}(H_a,t)$ and
$(V,v)\gets\alg{Kernel}(H_bU,u)$. Propagate failure. Put $T=UV$.
\item Return $W=[P_0\ P_1T]$ and the concatenated shift
$(\delta_0,v+h)$.
\end{procedure}

\begin{proof}[Proof of Lemma~\ref{lem:ker}]
If $H_a$ has full row rank, a prescribed top output has a particular
preimage $x$. Every other preimage is $x+Uy$. Thus the bottom output
can be prescribed independently exactly when $H_bU$ has full row
rank. When both calls succeed, the columns of $UV$ are independent
and span $\ker H$ over $\Lrat$. The one-row test has the same
contract. Equation~\eqref{eq:narrow} and invertibility of $P$ show
that $W$ is a kernel basis for $G$.

We have $\Bound(T;t,v)$ and $\mass{v}\le\mass{t}$ by composition.
Adding $h$ to both shifts preserves this relation, so
$\Bound(P_1T;s,v+h)$. There are $\ell-r$ columns in $T$, and
\[
  \mass{\delta_0}+\mass{v}+(\ell-r)h
  \le\mass{\delta_0}+\mass{t}+(\ell-r)h\le S .
\]
For $r\ge2$ each child has at least $r/3$ rows and at most $3r/2$
columns. Its width is at least its row count because $\ell\ge r$.
The dimensions, the bound on shift sum, and the conditions involving
$D,N$ therefore hold recursively. In particular the width is at most
five times the row count.

It remains to check the local work. Since $rh\le2S+r\le D$ and
$b\le5r$, the approximation costs at most $100fr$. The four
possible further products are
\[
              GP_1,\qquad H_bU,\qquad UV,\qquad P_1T .
\]
For the first use the intermediate and final shifts $s,\delta_1$,
for the second $t,u$, for the third $u,v$, and for the last
$\delta_1,v+h$. The required left factor always satisfies the bound
with row shift zero, by dropping any nonnegative row shift.
All shift sums are at most $D$ since $S+rh\le3S+r\le D$.
Lemma~\ref{lem:uneven} with dimension cap $5r$ charges at most
$70pDr\le70fr$ per product. The scalar scan, when needed, costs
at most $D+1$ tests. Selecting columns and removing an initial
coefficient window merely reindex cells. Thus $400fr$ covers the work
at a node. The row counts of the two recursive calls sum to $r$,
and balanced splitting gives at most $\lambda(r)$ levels. This
also bounds a path ending in failure.
\end{proof}
\section{Polynomial products and the cost of one trial}\label{sec:products}

The kernel proof needs two forms of multiplication. The first is for
a short common precision. The second allows the degrees to be very
uneven. We start with the reduction from the second to the first,
since it explains the use of total degree.

\begin{lemma}[Uniform product]\label{lem:uniform}
For matrices with all dimensions at most $b\le40N$, and entries of
degree at most $d$ for $1\le d\le D$, a polynomial product costs at most
$pb^2d$ nodes, with $p$ as in~\eqref{eq:fees}.
\end{lemma}

\begin{lemma}[Uneven product]\label{lem:uneven}
Suppose the dimensions are at most $b$, $1\le b\le D$, $2b\le40N$,
and $\Bound(A;0,s)$, $\Bound(B;s,t)$ with
$\mass{s},\mass{t}\le D$. The product $AB$ costs at most
$14pbD$ nodes.
\end{lemma}
\begin{proof}
Put $d=\ceil{D/b}$. Split column $j$ of $A$ into
$1+\floor{s_j/d}$ consecutive pieces of length $d$. Write
$A_{*,j}=\sum_i z^{id}A_{*,(j,i)}'$ for the split columns, all
of degree less than $d$. There are at most $b+D/d\le2b$ pieces.
For the matching row of the right factor take
$B'_{(j,i),*}=z^{id}B_{j,*}$. Now $A'B'=AB$, and
\[
          id+\deg B_{jk}\le s_j+\deg B_{jk}\le t_k
\]
for every nonzero entry. Thus the shifted copies have not inflated
the output column bounds. Split the columns of $B'$ using $t$ in
exactly the same way, producing at most $2b$ columns. Multiply the
two short arrays once and reassemble each output column with the
powers of $z$ from the second split.

Both splits and the inserted zeros are address choices. Each output
coefficient can receive contributions from at most three consecutive
pieces since a piece product has degree at most $2d$. The cost is at
most $p(2b)^2d+3b(D+b)\le14pbD$ by $bd\le2D$ and $p\ge1$.
\end{proof}

\subsection{Uniform multiplication over arbitrary fields}
We give details to avoid assuming an FFT oracle or roots of unity
in the input field. The construction uses the idea of adjoining a
root in a quotient algebra, in the spirit of Cantor and
Kaltofen~\cite{CK}. In this subsection $\rho$ denotes a radix, unrelated
to the weights. Take $\rho=2$ unless the field has characteristic
two, in which case take $\rho=3$.

\begin{proof}[Proof of Lemma~\ref{lem:uniform}]
Consider first inputs of length $d_0=\rho^s$, meaning every degree
is strictly smaller than $d_0$. Let $T(s)$ be a node bound for this
length and dimension cap $b$. We show
\begin{equation}\label{eq:fft}
       T(s)\le 2\,000\,000\,(s+1)^{23}\rho^s Rb^2 .
\end{equation}
When $s<12$, compute the coefficient convolution directly using
padded field products and entrywise additions. At most $2d_0$
coefficients with at most $d_0$ summands each fit in
$8d_0^2Rb^2$, and $8\cdot3^{11}\le2\,000\,000$.

For $s\ge12$ put
\[
 a=\rho^{\ceil{s/2}},\quad m=\rho a,\quad n=\rho m=\rho^t,\qquad
 t=\ceil{s/2}+2 .
\]
Cut each entry into at most $a$ blocks of length $a$. Treat a block
as a polynomial in $y$ and perform a length-$n$ convolution in the
block index over the ring
\[
       \mathcal R=\K[y]/(1+y^m+\cdots+y^{(\rho-1)m}).
\]
The block index cannot wrap around since $2a\le n$. The product
blocks have degree less than $2a\le m$, so they can be recovered
uniquely. Substituting $y=z$ and shifting block $j$ by $ja$
then gives the required polynomial product.

\emph{Why the transform is invertible.}
Write $\xi$ for the residue of $y$. We have $\xi^n=1$ and $n$ is a
unit. For $0<j<n$, write $j=\rho^v u$ with $\rho\nmid u$.
Group the terms of $\sum_{i=0}^{n-1}\xi^{ij}$ into cycles under the
index shift $n/\rho^{v+1}$ modulo $n$. The ratio within each cycle
is $\xi^{mu}$, and each consecutive group of $\rho$ terms sums to
zero by the defining relation, since multiplication by $u$ permutes
the residues modulo $\rho$. This proves orthogonality without
dividing by $\xi^j-1$. The transform at $\xi$ followed by that at
$\xi^{-1}$ therefore gives $n$ times the input. Expansion of the
product of two transforms gives convolution, preserving the order
of the matrix factors.

\emph{How the ring operations are implemented.}
Store a representative of degree less than $n$ in ordinary field
cells. Multiplication by a power of $\xi$ is a cyclic shift.
Products of two representatives are ordinary polynomial products
of length $n$ followed by folding the high half into the low half,
using $y^n=1$. If $A(y)$ of degree below $n$ represents $B(y)$ of
degree below $m$, then, for $0\le j<m$,
\[
       [y^j]B=[y^j]A-[y^{j+(\rho-1)m}]A .
\]
Indeed $A-B$ is the modulus times a polynomial of degree below $m$,
so the low and last length-$m$ blocks of that difference coincide.
This recovers the short convolution coefficients. The inverse scale
is applied by constructing $n$ as a sum of ones and dividing.

\emph{Counting nodes.}
Splitting transform indices by residues modulo $\rho$ gives $\rho$
transforms of length $n/\rho$ at $\xi^\rho$. Each of the $n$ outputs
then combines at most three shifted length-$n$ arrays. Allowing $6n$
nodes per output per stage gives $6n^2t$ per scalar transform.
There are two forward transforms and one inverse on at most $b^2$
entries each. There are $n$ recursive matrix products of length $n$.
Folding takes $n^2b^2$ additions. Constructing $n$, subtracting and
scaling the short blocks, and reassembling cost at most
$n+2nmb^2+6d_0b^2$ further nodes, as only neighboring blocks overlap.
Using $d_0\le n^2$,
\[
       T(s)\le nT(t)+40(t+1)n^2 Rb^2 .
\]
Now $n^2\le243\rho^s$, $4(t+1)\le3(s+1)$ and
$486(3/4)^{23}\le1$. Substitution of the induction hypothesis gives
\eqref{eq:fft}, bounding the additive term by a second copy of the
recursive allowance.

Finally take $s=\ceil{\log_\rho(d+1)}$ for degree bound $d$.
Then $d<\rho^s\le6d$ and $s+1\le\lambda(D)+1$. Inserting these in
\eqref{eq:fft} gives the claimed budget.
\end{proof}

\subsection{Returning to the recovery tree}\label{sec:trialcost}
The root shift has sum $2\sum_e\rho_e\le2\Lambda$. By
Lemma~\ref{lem:ker} and~\eqref{eq:shift} neither child of a
compression inherits a larger sum. At a recovery node on $k\ge2$
pairs the frozen half has $r$ rows with $2k/3\le r\le2k$ and
$b=2k$ columns. At the root the two kernel calls have $(r,b)$ equal
to $(2N,4N)$ and $(2N,2N)$. All satisfy the hypotheses of the lemma
with $D=32\Lambda$.

For a compression with $b$ parent columns the kernel costs at most
$400gb$. Its two products cost at most $28pbD$ by
Lemma~\ref{lem:uneven}. Picking rows or forming their sums takes
at most $b(D+b)$ additions. Thus $500gb$ suffices for compression
after the rows have been specified, and $1100gk$ covers a half step
including row selection at $b=2k$. At a leaf the two scalar
determinants use four polynomial products, two differences and
coefficient scans, within $16g$ nodes. The two half steps and
balanced recursion therefore cost at most $2200gk\lambda(k)$.
At the root, access to~\eqref{eq:wide}, the first compression,
and the square rank test cost at most $3700gN$ together. For example,
the compression uses at most $2000gN$, the sum and square test
$900gN$, and forming the constant and signed monomial entries fits
in the remaining $800gN$. Thus a fixed trial takes at most
\begin{equation}\label{eq:trialcost}
             T_*=6000gN\lambda(N)
\end{equation}
plan nodes. All comparisons of orders are made by scanning
individual coefficients. The depth calculation uses a separate
bound on the shift sum of each child. It never assumes that the two
children partition that sum.
\section{Random labels over the input field}\label{sec:fields}

For a single trial we want $Q\ge2N$ distinct labels. Asking for a
large enough field would exclude, for example, binary inputs. There
is a second issue. A polynomial irreducible over the prime field can
split over the input field. Treating its quotient as a field would
then make division and even the meaning of a pivot suspect. We give
a construction that works with scalar operations in $\F$ throughout.

\subsection{A table of labels}
Put $t=\ceil{\log_2(2N)}$ and $Q=2^t$. Form the field elements
$0,1,\ldots,Q-1$ by addition and test the positive ones for zero.
If none is zero, the table already gives $Q$ distinct labels. Regard
this case as having one component, $\ell=1$. Otherwise the first
positive zero is the characteristic $p_0<Q$. Let
\[
    \ell=\ceil{\log_{p_0} Q}\le t,\qquad
    Q\le p_0^\ell<p_0 Q<Q^2 .
\]
We seek a monic irreducible polynomial of degree $\ell$ over the
prime field. For each of the $p_0^\ell$ candidates use its companion
matrix $M$ over $\F$ and test
\begin{equation}\label{eq:sieve}
             M^{p_0^j}-M\ \text{is invertible for every }1\le j<\ell .
\end{equation}
For a polynomial $x^\ell-\sum_{i<\ell}a_ix^i$, columns of $M$ are
the successive shifted unit columns with last column $(a_i)_i$.
For any root $\theta$, the row $(1,\theta,\ldots,\theta^{\ell-1})$
is a left eigenvector of $M$. A reducible candidate has a root of
degree $j<\ell$ fixed by the $j$th power of Frobenius, so it fails
\eqref{eq:sieve}. An irreducible candidate has $\ell$ distinct roots
of degree $\ell$. Their eigenvectors form an invertible Vandermonde
matrix and each test succeeds. Existence follows from the finite
field of order $p_0^\ell$, whose multiplicative generator has
degree $\ell$ over the prime field. These arguments use an algebraic
closure for the proof only.

Choose $Q$ distinct polynomials of degree below $\ell$ over the prime
field in a fixed order. Store their evaluations at $M$. For each
individual root $\theta_i$ the corresponding evaluations at $\theta_i$
are distinct, since no nonzero polynomial of degree below $\ell$
can vanish there. Thus a common $t$-bit index gives a valid uniform
label for \emph{each} component.

\subsection{Branching when the modulus splits}\label{sec:splitfield}
Let $V$ be the matrix of the eigenvectors just described.
An $\ell\times\ell$ matrix $A$ encodes $(a_1,\ldots,a_\ell)$ if
$VAV^{-1}=\diag(a_i)$ over the closure. The scalar $x\in\F$ is
encoded by $xI$. Neither $V$ nor a root is computed. Addition,
subtraction and multiplication of encodings act componentwise.

\lead{Reciprocals on all components}
Apply~\eqref{eq:prof1} to $A^3$ with zero shifts, obtaining a matrix
$L$ such that $A^3LA^3=A^3$. Then $ALA$ encodes the tuple with entry
$a_i^{-1}$ for $a_i\ne0$ and zero otherwise. To verify this, put
$B=VLV^{-1}$. Where $a_i a_j\ne0$, the equality
$a_i^3 B_{ij} a_j^3=\mathbf1_{i=j}a_i^3$ forces the off-diagonal
entry to vanish and the diagonal entry to be $a_i^{-3}$. Multiplying
on both sides by $\diag(a_i)$ kills all other rows and columns.
In particular $A(ALA)$ encodes the indicator of the nonzero components.

\lead{Zero tests and restarts}
Keep a matrix $S$ encoding the indicator of the active components.
Initially $S=I$. When a simulated field program tests $A$, form
$T=S A(ALA)$. Test all entries of $T$ for zero. If $T=0$, keep $S$
and follow the zero branch. Otherwise keep $T$ and follow the
nonzero branch. In both cases the active set stays nonempty and all
retained components agree with the branch. Quantities already
available need only have the required values on this set.

At a leaf record the returned candidate. It is a valid fixed-label
answer for every component remaining there. Subtract that leaf's
indicator from the indicator at the start of the pass. If any
components remain, restart from the original data and the same
label indices on those components. Each pass removes a nonempty
subset, so at most $\ell$ passes cover all components. This proves
both facts needed later. Every recorded set is feasible, and the
list includes a correct answer for any particular component whose
root order was good. The random events on different components need
not be independent.

\lead{Square products}
To multiply two $b\times b$ arrays of encodings, group their entries
by the $\ell\times\ell$ internal indices. Denote the resulting
$b\times b$ matrices by $A^{ij}$ and $B^{ij}$. Output slot $(i,j)$
is $\sum_k A^{ik}B^{kj}$. This uses $\ell^3$ square products of order
$b$ over $\F$ and at most $\ell^3b^2$ scalar additions. In particular
the square-product hypothesis is used only over the stated input
field and only within the stated dimension cap.

\subsection{Cost of setup and simulation}
Write $B(q)=(q+1)^4$. At dimension $\ell$, ordinary multiplication
takes at most $2B(\ell)$ nodes. For elimination use the bound
$20R'\ell^2\lambda(\ell)$ from Section~\ref{sec:kernel} with the
local square price $R'=2\ell+1$ from dot products.
This is at most $40B(\ell)$. Testing invertibility therefore costs
at most $44B(\ell)$, by forming $AL-I$ for $ALA=A$ and scanning its
entries. The criterion is valid because an invertible $A$ forces
$AL=I$, and a right inverse of a square matrix suffices. Empty
matrices pass with the same bound. Forming the reciprocal above
uses at most $48B(\ell)$ nodes. Masking, scanning, dividing and
all other scalar instructions each fit in $100B(\ell)$. The
square-product calculation fits the same overhead factor per
allowed node. Testing the remaining indicator and removing a leaf
indicator cost at most $2B(\ell)$ per pass. Thus a whole trial over
all components uses at most
\begin{equation}\label{eq:coded}
          T_{\rm sim}=(2B(t)+100B(t)T_*)t
\end{equation}
raw field nodes.

For setup, powers with exponent at most $2^{2t}$ take at most
$2(2t)$ small matrix products by binary powering. Including a
subtraction and an invertibility test, each check in~\eqref{eq:sieve}
fits in $50B(t)(2t+1)$ nodes. A table entry uses at most
$t(4B(t)t+2B(t))+B(t)$ nodes by forming the powers, scaling and
summing. With at most $Q^2$ candidates and $t$ checks each, a setup
budget is
\begin{equation}\label{eq:prep}
 \begin{aligned}
    T_{\rm prep}={}&Q^2+Q+Q^2t\,50B(t)(2t+1)\\
       &+ Q\bigl(t(4B(t)t+2B(t))+B(t)\bigr).
 \end{aligned}
\end{equation}
The first two terms allow separate construction and inspection of
the integer constants. Setup is shared by all trials.
\section{One program for all weights}\label{sec:assembly}

There is a quantifier issue in turning the preceding calculations into
a finite arithmetic tree. For a given list of weights each coefficient
array has a known finite shape. The theorem, however, puts the program
\emph{before} the weights. Simply taking a different tree for every
possible array length would give a weaker statement.

\lead{A finite cutoff}
For a fixed $N>0$ define
\begin{equation}\label{eq:cut}
 B_N=4N+5\cdot2^N\cdot88(N+1)^4+2N+4+(10N+8)2^N .
\end{equation}
This is an upper bound for testing every subset and choosing the
best one, excluding the common initial size scan. Indeed read the
two twists at cost $4N$. Each subset needs two principal-minor
tests using the $44B(N)$-node elimination above. They include the
empty minor and either test may reject. A failed subset gives
$\fail$. All successful subsets are scored with their original
signed weights.

To check the selection cost, a score takes at most $1+5N$ operations
by scanning the membership bits and adding the selected weights.
A comparison of two candidates including both tags, both scores
if needed, and the choice costs at most $10N+8$. A feasible set
beats $\fail$ even when its weight is negative. For $a$ candidates
the initial empty result, selection, copying the membership bits
and writing the output tag take at most $2N+4+(10N+8)a$.
The subsets in~\eqref{eq:cut} are a fixed enumeration. Their tests
are paid for separately.

If $\Lambda>B_N$, this entire alternative costs less than
$\Lambda$. If $\Lambda\le B_N$, then $|w_e|\le B_N$ and a finite
tree can identify each integer by asking successively about
$0,-0,1,-1,\ldots,B_N,-B_N$. This costs at most $4(|w_e|+1)$
per coordinate. Together with the twists the cost is at most
$8\Lambda$. All coefficient locations can now be fixed on that
branch. The very large cutoff is a device for the finite-tree
quantifiers. It also illustrates why the path bound gives no small
upper bound on the size of the tree.

\begin{procedure}{alg:main}{Maximum-weight common set}
\item If $N=0$, return $\varnothing$. Compute
$\Lambda=N+\sum_e |w_e|$. If $\Lambda>B_N$, use the exhaustive
branch of~\eqref{eq:cut} and return its best answer.
\item Put $t=\ceil{\log_2(2N)}$, $Q=2^t$, $u=\ceil c\,t$.
Read both twists, identify the weights on the bounded branch and
read $uNt$ fair bits in blocks of $t$.
\item Prepare the table of $Q$ labels. For each of the $u$ trials
use one block per element as its label index. Simulate
Algorithm~\ref{alg:trial} as in Section~\ref{sec:splitfield},
retaining at most $t$ candidates per trial.
\item Compare the resulting candidates using the original signed
weights. Emit the best set or $\fail$ if no candidate is a set.
\end{procedure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
All branches are finite. The size scan and cutoff comparison take
at most $5N+4$ operations by a read, sign test, possible negation and
accumulation for each weight, including initialization and the final
addition of $N$. The large-weight branch is exact by enumeration.
On the other branch, feasibility and weights are preserved by the
embedding into the algebraic closure because the principal
determinants map injectively and the weights are separate.
Proposition~\ref{prop:fixed} and the simulation thus guarantee
soundness on every tape. In particular an infeasible input can only
give $\fail$.

Assume feasibility and fix just one component of the label table.
On that component, independent uniform bit blocks give independent
uniform labels. By Proposition~\ref{prop:count} the chance of missing
the optimum order in one trial is at most $N/Q\le1/2$. The simulation
covers this component. Trials use disjoint bits, so the chance that
none of them supplies an optimum is at most
\[
        2^{-u}=Q^{-\ceil c}\le(N+1)^{-c}.
\]
One optimum in the list suffices. This proof also explains why
restarting the simulation uses no extra randomness.

For clarity, the entire worst-case cost on the bounded branch is
at most
\begin{equation}\label{eq:total}
 \begin{aligned}
  &5N+4+8\Lambda+2uNt\\
  &\quad{}+5(T_{\rm prep}+uT_{\rm sim})+2N+4+(10N+8)ut .
 \end{aligned}
\end{equation}
The factor five converts the raw nodes to actual instructions with
accesses. The term $2uNt$ reads and tests the bits. Put
$H=\ceil{\log_2(\Lambda+1)}+7$ and $P=RN\Lambda$. Then
$t+1,\lambda(D)+1,\lambda(N)\le H$, $Q\le4N$, and
$N^2,\Lambda\le P$. Substituting
\eqref{eq:fees}, \eqref{eq:trialcost}, \eqref{eq:coded} and
\eqref{eq:prep} gives
\begin{align*}
 T_{\rm prep}&\le4000N^2H^6,\\
 T_*&\le 2\,304\,000\,000\,000\,PH^{26},\\
 T_{\rm sim}&\le 231\,000\,000\,000\,000\,PH^{31}.
\end{align*}
For example, the setup estimate follows from $B(t)\le H^4$,
$2t+1\le2H$ and $Q^2\le16N^2$. The trial coefficient is
$6000\cdot12\,000\,000\cdot32$. The last estimate absorbs the
factor $100B(t)t$ and the indicator checks. With
$u=\ceil c\,t$, expression~\eqref{eq:total} is at most
$12\cdot10^{14}\ceil c\,PH^{32}$. This also covers the exhaustive
branch including the size scan. Finally
\[
        R\le (C\,40^{\omega-2}+2)N^{\omega-2}
\]
by~\eqref{eq:price}. This yields~\eqref{eq:bound}. For $N=0$ the
empty principal minors are both one and the stipulated output costs
one.
\end{proof}
\section{What the formal proof establishes}\label{sec:proof}

The accompanying Lean~4 development~\cite{Lean} formalizes the
existence theorem for the charged interpreter. Its main statement
has the quantifier order
\[
       \text{multiplication guarantee},\ c>0
          \quad\Longrightarrow\quad
       \exists M\ \forall I,\quad
       \mathsf{Solves}(M,I,c,\costB(N,\Lambda(I)))
\]
for a fixed ground type and field, with the separate empty case.
Here $\mathsf{Solves}$ refers to the result and cost of
\emph{one and the same evaluation} on each tape. The probability
is a ratio of finite counts on the tape space. The closed Strassen
and cubic versions discharge the multiplication guarantee.
The proof is an existence proof of finite programs. In particular it
does not certify the running time of the Lean elaborator or of a
separate software implementation.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Mathematical statement & Lean declaration within \code{Delta}\\
\midrule
Theorem~\ref{thm:main} & \code{weighted\_delta\_intersection}\\
Corollary~\ref{cor:projected} & \code{Projection.weighted\_projected\_intersection}\\
Triangle identity~\eqref{eq:triangle} & \code{Example.triangle\_formula}\\
Proposition~\ref{prop:count} & \code{Input.good\_label\_count}\\
Proposition~\ref{prop:fixed} with a public size cap & \code{fixed\_label\_program}\\
Lemmas~\ref{lem:recover} and~\ref{lem:ker} & \code{recover}, \code{kernel}\\
Lemma~\ref{lem:uniform} & \code{uniform\_fast}\\
Section~\ref{sec:fields} & \code{Seed.prepare}, \code{SplitField.simulate}\\
Section~\ref{sec:program} & \code{Plan.realizeWith}, \code{Accounting.array\_spec}\\
\bottomrule
\end{tabular*}
\end{center}

The fixed-label statement is phrased using the equivalent
presentation in which twists are represented by attaching auxiliary
leaves. The identity \code{Input.attachedDet\_eq} identifies the
determinants at \emph{every} partial state, including singular states.
The triangle and projected statements are separate results. The main
theorem does not require either as a hypothesis.

\Needspace{10\baselineskip}
\lead{Reproducibility}
The companion project
\companion{}
pins Lean and mathlib at \code{v4.37.1}. For the proof inputs, check out
\href{https://github.com/tomabou/deltamatroid-intersection/tree/9b5e57bc60f285f3674bad76a0fd12a35676eee5}{commit \code{9b5e57bc60f2}}.
Run
\code{bash scripts/verify.sh} from the project root. The checked
snapshot has 88 library modules and an axiom audit of 19 declarations.
Their transitive axiom sets contain only \code{propext},
\code{Classical.choice} and \code{Quot.sound}. The SHA-256 digest of
the proof input manifest \code{PROOF-SHA256SUMS} is
\begin{center}
\footnotesize\texttt{018ac108ef0e1eb86680da100941389fb74af2667ceaf81a3d1070a0be084bf0}.
\end{center}

\lead{A finite check of the decision rule}
Run \code{python3 examples/triangle.py} from the project root.
This script expands the determinant
in~\eqref{eq:pick} directly over $\F_7[z]$ and compares the resulting
choices with the recursive Python implementation. For the
tie-breaking rule that keeps the current vertex, in the order
$1,2,3$, the full enumeration gives
\begin{center}
\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrl@{}}
\toprule
Condition on labels & Count & Trial result\\
\midrule
$\alpha_2+\alpha_3\ne0$ & $294$ & $12$ or $13$, weight $5$\\
$\alpha_2+\alpha_3=0$, $\alpha_1\ne0$ & $42$ & $23$, weight $4$\\
$\alpha_2+\alpha_3=0$, $\alpha_1=0$ & $7$ & $\fail$\\
\bottomrule
\end{tabular*}
\end{center}
The counts follow directly from~\eqref{eq:triangle} and the first
comparison in Figure~\ref{fig:triangle}. The example checks the
endpoint inequality for all $27$ partial states of each labeling.
It is a way to inspect cancellation independently of the kernel
algorithm. The general proof does not rely on this enumeration.

\lead{Further questions}
The proof uses the lowest surviving coefficient twice, to make safe
decisions and to count labelings. A deterministic choice of labels
that preserves this coefficient within the same operation bound
would remove the source of error. The other question is whether one
can obtain the same total-degree bound with an explicit uniform
implementation that charges the management of all dynamic indices.
Neither question is settled by a small path length alone.

\lead{AI assistance}
OpenAI Codex assisted with mathematical development, the Lean
formalization, verification runs, manuscript drafting and the editorial
revision of the comparison and reading guide.
The formal checks cover the Lean statements. The exposition and the
comparisons with prior work require separate scholarly assessment.
\clearpage
\begingroup
\small
\phantomsection
\endgroup
\end{document}